\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.11in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exponential Decay in the Two-Dimensional Quantum Heisenberg Model at All Positive Temperatures},pdfauthor={Sayed Barez}}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{definition}

\allowdisplaybreaks[1]
\title{\LARGE Exponential Decay in the Two-Dimensional Quantum\\[3pt] Heisenberg Model at All Positive Temperatures}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove exponential decay of spin correlations in the nearest-neighbor quantum Heisenberg model on the square lattice at every positive temperature. The estimate holds for both ferromagnetic and antiferromagnetic exchange and for every fixed finite spin. It is uniform in the volume and the imaginary-time separation. For arbitrary bounded signed couplings we first obtain decay faster than any power by constructing local operators on disjoint annuli that implement a spin rotation and have small conditional second moments. When the bond signs factor through vertex signs, a four-point inequality for ordered spin insertions and a rotation across a cut give exponential decay.
\end{abstract}

\section*{Introduction}

The Mermin--Wagner theorem \cite{MW} excludes spontaneous magnetic order for finite-range
isotropic Heisenberg models in dimension two at positive temperature. This leaves open the rate
at which two-point correlations vanish. We study the quantum model directly in finite volume. Our
estimate gives a finite spatial correlation length for every fixed positive temperature, with no
restriction on the size of the inverse temperature.

Let $\Lambda$ be a finite subgraph of $\mathbb Z^2$ with the ambient sup distance, or a square
torus of even side with the periodic sup distance. The Hilbert space is
$\bigotimes_{x\in\Lambda}\mathbb C^{2s_x+1}$. Write $\mathbf S_x=(S_x^1,S_x^2,S_x^3)$ for the
usual spin matrices at $x$, with $\hbar=1$ and $s_x\in\{\tfrac12,1,\tfrac32,\ldots,S\}$. With the
inverse temperature included in the dimensionless bond strengths, put
\[
 K=\sum_{e=xy} b_e\,\mathbf S_x\cdot\mathbf S_y,\quad
 \langle O\rangle=\operatorname{Tr}(O e^K)/\operatorname{Tr}(e^K),\quad |b_e|\le b<\infty .
\]
For the Hamiltonian $-\sum_{xy}J_{xy}\mathbf S_x\cdot\mathbf S_y$ this convention means
$b_{xy}=\beta J_{xy}$. We work at zero external field.

\begin{mainthm}\label{thm:thermal}
Suppose that $b_{xy}=\eta_x\eta_y|b_{xy}|$ for vertex signs $\eta_x\in\{-1,1\}$. For each finite
$S$ and $b$ there are $C<\infty$ and $m>0$, independent of $\Lambda$, such that for every pair of
sites, $a,d\in\{1,2,3\}$ and $0\leq u\leq1$,
\[
 \left|\frac{\operatorname{Tr}(S_x^a e^{uK} S_y^d e^{(1-u)K})}{\operatorname{Tr}e^K}\right|
 \le C e^{-m\|x-y\|_\infty}
 \tag{1}\label{eq:h1}
\] 
Without the sign condition, the same left side is bounded by $C_M(1+\|x-y\|_\infty)^{-M}$ for
every $M>0$, uniformly in the same parameters.
\end{mainthm}

The constant choice of signs covers ferromagnets and the two-coloring of the square lattice
covers antiferromagnets. The estimate passes to thermodynamic limits of these correlations. The
variable $u$ measures a fraction of the thermal imaginary-time circle. No uniform bound as
$\beta\to\infty$ is asserted.

\paragraph{Method.}
The noncommuting rotation identity and Fourier family come from the classical $O(n)$ argument of
OpenAI \cite[Sections~2--3]{Classical}. For a related treatment of the classical model see Ding,
Huang and Yang \cite{DHY}. In the quantum setting we use the differentiation identity of Hastings
\cite{Hastings} to represent a rotation by an operator in a thick annulus. The key estimate in Section~\ref{sec:h2}
bounds its second moment after a distant positive insertion. Neutrality allows these bounds to be
iterated across disjoint annuli. This first part uses standard Lieb--Robinson estimates \cite{NS}
and works with arbitrary bond signs.

The second part converts rapid decay to exponential decay in Section~\ref{sec:h6}. We give a zero-field tensor proof of a
four-point inequality motivated by Cao, Yu and Li \cite[Theorem~3.2]{CYL}. It applies to ordered
insertions with either sign of exchange under the vertex sign hypothesis. A rotation on one side
of a cut cancels the disconnected contribution and yields a contraction.

Throughout the proof $C,c>0$ may change from line to line, and the same letters used as
subscripts or rotation generators have their indicated local meaning. We write $[X,Y]=XY-YX$.

\section{Localized logarithmic derivatives}\label{sec:h1}

Orient edges in positive coordinate directions. For \(A_e\in\mathfrak{so}(3)\) replace each bond
by \(b_e\mathbf S_x^t e^{A_e}\mathbf S_y\), yielding \(K(A)\). Write \(Z=\operatorname{Tr}e^K\),
\(W_B(A)=\operatorname{Tr}(B e^{K(A)})/Z\).
For an edge direction \(i\) let \(D_i\) denote directional differentiation. Complex directions
denote multilinear extension at real parameters. Define
\[
 F_i(A)=\int_{\mathbb R}p(t)e^{itK(A)}(D_i K(A))e^{-itK(A)}\,dt,\quad
 p(t)=\sum_{n=0}^\infty\frac4{(2n+1)\pi}e^{-(2n+1)\pi|t|}.
\]
Termwise transformation gives \(8\sum_{n\ge0}((2n+1)^2\pi^2+u^2)^{-1}=2\tanh(u/2)/u\), by the
product for \(\cosh(u/2)\). Entrywise in the eigenbasis,
\[
 D_i e^{K(A)}=F_i(A)\circ e^{K(A)},\quad L\circ M=(LM+ML)/2 .
 \tag{2}\label{eq:h2}
\]
Iterated derivatives of \(W_B\) act on \(B\) by composing \(D_i+F_i\circ\), taking the
expectation at zero at the end.

\subsection{Locality and positive insertions}
For unit single-edge directions, the operators \(F_i,D_jF_i,D_kD_jF_i,D_lD_kD_jF_i\) are
exponentially localized. Namely each such kernel with labels \(e_1,\ldots,e_r\) is a sum over
\(m\ge0\) of terms supported within distance \(m+2\) of \(e_1\), zero unless all labels are in
this ball, of norms bounded by \(C e^{-c m}\). Constants may change. For \(F_i\), cut \(K(A)\) to
a ball of radius \(m+2\) around \(e_i\). The error is exponentially small by Lieb--Robinson and
Duhamel comparison for \(|t|<c_0m\) with \(c_0\) small (sum over at most quadratically many
boundary terms), and by the tail of \(p\) for larger times. This holds uniformly in real
parameters since interaction norms remain bounded. The derivatives of either formula in single
edge directions to any fixed order \(k\) are bounded by integrating \(C_k(1+|t|)^k p(t)\), using
Duhamel and unitarity. Hence derivatives through order three of the difference are exponentially
small too. Use forward differences of step \(e^{-cm/5}\) on a difference bounded by \(Ce^{-cm}\),
with bounded fourth derivatives for the error. Subtract consecutive ball restrictions.
Commutators of two such kernels with total label count at most four are likewise localized. Terms
on disjoint balls commute and overlapping balls fit in a ball of radius at most a fixed multiple
of the sum of their radii. In particular these kernels have norm exponentially decaying in label
diameter.

Work on a square annulus of radii \(N,2N\) (on tori assume side \(>8N\)), all source edges there.
Let \(D\) be supported at distance at least \(N/5\) from the entire geometric annulus, put
\(B=D^*D\) and
\[
 \phi(L)=\langle D^* L D\rangle,\qquad b_D=\phi(1).
\]
Truncate the local kernels to radius \(N/40\), commuting them past \(D,D^*\). Denote by \({\cal
E}_D\) any error bounded by \(C e^{-cN}\|D\|^2\), absorbing polynomial factors by reducing \(c\).
All sums below, up to order four, have polynomially bounded sizes, coefficients and operator
norms apart from \(D\). Thus \(W_B\) derivatives equal \(\phi\) of the differential operators
applied to the identity, up to \({\cal E}_D\). For arbitrary remote insertion \(O\) the
corresponding error is \(Ce^{-cN}\|O\|\).

\subsection{Second derivatives along gradients}
Let \(a,b',c\) denote infinitesimal rotations about coordinate axes \(1,2,3\), with \([a,b']=c\).
For any axis \(g\) write \(F_g(v)=\sum_e v_e F_{eg}(0)\). For \(v=df\), \(df(xy)=f(y)-f(x)\),
with \(f\) supported in the annulus, independent rotations at the sites give \(W_B(tvg)=W_B(0)\).
Write
\[
 Y_{ij}=F_i\circ F_j+(D_iF_j+D_jF_i)/2.
\]
The second derivative is \(\phi(Y_{ij})+{\cal E}_D\). The derivative kernels are bounded on
\(\ell^2\) by exponentially summable rows and columns (using the norms of their entries).
Differentiating in \(v,\bar v\) gives
\[
 \phi(F_g(v)^*F_g(v))+\phi(F_g(v)F_g(v)^*)\le C b_D\|v\|_2^2+{\cal E}_D .
 \tag{3}\label{eq:h3}
\]
For any edge form \(h\), exact or not, positivity of \(F_g(h)\circ F_g(h)^*\) gives
\[
 -D^2 W_B(hg,\bar h g)\le C b_D\|h\|_2^2+{\cal E}_D .
 \tag{4}\label{eq:h4}
\]
Gauge invariance permits adding a gradient supported as above to either argument of this bilinear
response.

\section{A conditional fourth-order estimate}\label{sec:h2}

Let \(f_i\) be complex potentials supported inside the annulus, \(u_i=df_i\), and set
\[
 T_{el}=\sum_i u_i(e)\overline{u_i(l)},\quad
 Y=\sum_i Y_{u_i a,\bar u_i b'},\quad
 \rho_e=(\sum_l |T_{el}|^2)^{1/2}.
\]
Every row and column, and their conjugates, is a gradient. The following estimate is used for
families of at most polynomial size in $N$ with polynomially bounded entries, as in
Section~\ref{sec:h3}. In the error term the constants may depend on fixed polynomial bounds.
\begin{lem}\label{lem:fourth}
For the above family and the remote insertion of Section~\ref{sec:h1},
\[
 \phi(Y\circ Y^*) \le
 \sum_{i,j}D^4W_B(u_i a,\bar u_i b',\bar u_j a,u_j b')
 + C b_D \|T\|_{\rm HS}^2 + {\cal E}_D .
 \tag{5}\label{eq:h5}
\]

\end{lem}
\begin{proof}
Take labels \(1,2,3,4\) in the displayed order. Apply \eqref{eq:h2} in order \(1,2\) averaged
with \(2,1\), then \(3,4\) averaged with \(4,3\). In addition to \(Y_{12}\circ Y_{34}\), the
resulting expression inside \(\phi\) contains
\[
 \begin{aligned}
 &D_4D_3Y_{12}+F_3\circ D_4Y_{12}+F_4\circ D_3Y_{12}\\
 &\qquad+\tfrac12\sum_{(r,s)=(3,4),(4,3)}
 [ F_r\circ (F_s\circ Y_{12})-(F_r\circ F_s)\circ Y_{12} ] .
 \end{aligned}
\]
The bracket is a nested commutator \([F_s,[Y_{12},F_r]]/4\).
Expanding derivatives and commutators by Leibniz, each extra term is a product in some order of
localized kernels whose labels partition the four slots. Some kernel links the two pairs \(12\)
and \(34\). With no singleton, the only patterns are a single block of four or two cross pairs.
In either case two disjoint cross matches have exponential decay (halve the exponent in the first
case). After contraction with \(T_{el}\overline{T_{pq}}\), the sum is bounded by \(C\|T\|_{\rm
HS}^2\) in norm by the row and column sum bound on exponential convolution, interchanging \(p,q\)
as needed.

For one singleton, the other kernel has three labels. Sum the singleton first, giving a field
\(F_g(v)\) for a row, column or conjugate at its partner label \(e\). Cauchy--Schwarz in \(\phi\)
and \eqref{eq:h3} cost \(C b_D\rho_e\) times the norm of the other kernel, up to \({\cal E}_D\).
The remaining sum is at most
\[
 C\sum_{e,p,q}e^{-c\,{\rm diam}(e,p,q)}\rho_e |T_{pq}|
 \le C'\sum_e \rho_e^2 ,
\]
by the same row and column sum test.

For two singletons the other kernel \(L_{ep}\) links the pairs. Summing both singleton labels
gives two fields from rows or columns at \(e,p\). With \(L\) between them Cauchy--Schwarz gives
\(C b_D e^{-c\,d(e,p)}\rho_e\rho_p\), plus exponentially small error. If \(L\) is outside,
commute it through one field. Its commutator with that field has norm at most \(Ce^{-c' d(e,p)}\)
times the corresponding row norm, by the three-label commutator estimate and Cauchy--Schwarz in
the singleton label. The other field is bounded in \(\phi\) by \eqref{eq:h3}. These errors have
the same summable bound. Taking square roots of errors preserves exponential smallness with
reduced exponent since \(b_D\le\|D\|^2\). This proves \eqref{eq:h5}.
\end{proof}

\subsection{Cancellation by rotations}

For vertex functions define \(S(f,g)_{xy}=(f_xg_y-g_x f_y)/2\), and put \(Q=\sum_i S(f_i,\bar
f_i)\). The fourth derivative sum in \eqref{eq:h5} equals
\[
 D^2 W_B(Qc,\bar Q c)
 -\sum_{i,j} D^2 W_B(S(f_i,f_j)c,\overline{S(f_i,f_j)}c).
 \tag{6}\label{eq:h6}
\]
Indeed conjugating spins for a potential \(L\) in the first two axes supported in the annulus
replaces \(dL\) by
\(\log(e^{L_x} e^{L_y-L_x} e^{-L_y})\) on each edge. The linear term vanishes and the quadratic
term is \([L_x,L_y]/2\). The mixed quartic with two directions on each axis vanishes since it is
fixed by both half turns, whose fixed lines in \(\mathfrak{so}(3)\) are disjoint except at zero.
Only two pairings of second derivatives remain, giving \eqref{eq:h6}. This also gives
\[
 \sum_i D^2 W_O(u_i a,\bar u_i b')=D W_O(Qc)
 \tag{7}\label{eq:h7}
\]
for every remote insertion \(O\).

Modulo gradients, \(S(f,g)\) is the endpoint average of \(f\) times \(dg\), or minus that of
\(g\) times \(df\). Hence \eqref{eq:h4} bounds the second sum with its displayed minus sign from
above by \(C b_D\) times
\[
 \sum_{i,j}\min(\|f_i\|_\infty^2\|df_j\|_2^2,\|f_j\|_\infty^2\|df_i\|_2^2)
 \tag{8}\label{eq:h8}
\]
plus \({\cal E}_D\).

\section{Fourier tests and a neutral operator}\label{sec:h3}

Center the annulus at the origin. Choose a smooth \(\Theta\) identically 1 on a neighborhood of
the unit square \([-1,1]^2\) and 0 outside a compact subset of the square of radius 2. Put
\(h=d\Theta(\cdot/N)\). Take \(\chi\) smooth supported strictly in the annulus and equal to 1 on
the support of \(\nabla\Theta\) (in unscaled coordinates). Use
\[
 f_{m,\pm,p}(x)=r^{-3/2}(\chi\pm\partial_m\Theta/2)(x/N)\exp(2\pi i p\cdot x/(16N)),
\]
where $p\in\mathbb Z^2$, $r=|p|_\infty\in\{1,\ldots,N\}$, $\pm p_m>0$ and $m\in\{1,2\}$.
For this family
\[
 Q=-i\lambda(h+\delta),\qquad
 c_1\log N\le\lambda\le C\log N,\quad
 \|\delta\|_1\le C/N,\qquad \|T\|_{\rm HS}^2+\eqref{eq:h8}\le C\log N .
 \tag{9}\label{eq:h9}
\]
Here \(\delta\) is real. To check the formula, on direction \(j\) the frequencies of groups with
\(m\ne j\) cancel by reflection. For \(m=j\) the opposite half planes give the difference of
adjacent profile products, which is \(\partial_j\Theta\) at the scaled midpoint up to
\(O(N^{-2})\). Thus
\(\lambda=N\sum_{p_1>0,r\le N} r^{-3}\sin(2\pi p_1/(16N))\)
is comparable to the harmonic sum, with the lower bound from \(p_1=r\). Centered Taylor expansion
gives \(O(N^{-3})\) error per edge after dividing by \(\lambda\).

With \(O(r)\) modes on shell \(r\), \(\|f\|_\infty\le Cr^{-3/2}\), \(\|df\|_2\le Cr^{-1/2}\),
paired shells \(s\le r\) cost \(O(r^{-2})\) per pair of shells in \eqref{eq:h8}. For a single profile group, the
matrix \(U\) with columns \(r^{1/2}df_p\) has bounded operator norm. Indeed each directional
block splits by the product rule into the Fourier matrix on the torus of side \(16N\) (norm
\(16N\)) restricted to rows and columns, multiplied by a profile difference \(O(1/N)\) on rows
and \(r^{-1}\) on columns, plus the matrix multiplied by a bounded translated profile on rows and
\((e^{2\pi i p_j/(16N)}-1)/r=O(1/N)\) on columns. Hence \(U\,{\rm diag}(r^{-1})U^*\) has squared
Hilbert--Schmidt norm \(O(\log N)\), proving \eqref{eq:h9}.

\subsection{A neutral rotation on the annulus}
Assume \(D\) invariant under rotations about axis \(c\) of all sites inside radius \(N\),
separately from those outside radius \(2N\). Its support is as in Section~\ref{sec:h1}. Then
\(h\) can be dropped from either slot of the first term in \eqref{eq:h6} by a change of
variables. The remaining term costs \(C b_D\lambda^2\|\delta\|_1^2+{\cal E}_D\), by operator
norms. Combining Lemma~\ref{lem:fourth} with \eqref{eq:h6}, \eqref{eq:h8} and \eqref{eq:h9},
\[
 \phi(Y\circ Y^*)\le C b_D\log N+{\cal E}_D .
\]
Define
\[
 L=-\lambda^{-1}(Y-Y^*)/(2i)-F_c(\delta).
\]
This is self-adjoint and invariant under simultaneous rotations about \(c\). Indeed the imaginary
part antisymmetrizes the axes \(a,b'\) by the symmetry of \(Y_{ij}\) and Hermiticity for real
directions, and the kernels are equivariant under rotations. Also \(((Y-Y^*)/(2i))^2\le Y\circ Y^*\).

Truncate as in Section~\ref{sec:h1} (ball-restricted formulas remain equivariant), obtaining a
self-adjoint \(L_N\) of norm \(\le C N^C\), supported between radii \(0.9N,2.1N\) and invariant
about \(c\). Thus
\[
 \langle D^*L_N^2D\rangle\le \frac{C}{\log N}\langle D^*D\rangle + {\cal E}_D.
 \tag{10}\label{eq:h10}
\]
By \eqref{eq:h7} and \eqref{eq:h9}, taking the antisymmetrization at the operator level, for any
remote \(O\), even non-Hermitian,
\[
 \langle O L_N\rangle=D W_O(hc)+O_{\rm err}(e^{-c_0N}\|O\|).
 \tag{11}\label{eq:h11}
\]
In detail, \eqref{eq:h7} gives \(\langle O Y\rangle=-i\lambda D W_O((h+\delta)c)\) up to the
stated exponentially small error. Conjugating the directions only in \eqref{eq:h7} gives the
opposite sign for \(\langle OY^*\rangle\). Subtracting the \(F\) term removes \(\delta\) by
\eqref{eq:h2}. If \(O\) has unit charge in the interior and is supported off the annulus as in
Section~\ref{sec:h1}, the derivative in \eqref{eq:h11} equals \(\pm i\langle O\rangle\), by the
independent site rotations. Only its modulus matters.

\section{Iteration and imaginary time}\label{sec:h4}

\begin{proof}[Proof of the rapid decay estimate in Theorem~\ref{thm:thermal}]
Take \(r=\|x-y\|_\infty\) large. Start with \(O=S_x^+ S_y^-\), \(S^\pm=S^1\pm iS^2\). Use annuli
about \(x\) at radii \(N=4^j\) from \(\sqrt r\) through \(r/10\), in increasing order. At each
step multiply \(O\) by \(L_N\). Earlier annuli are strictly inside, separated by the required
distance, and chargeless. Equation \eqref{eq:h11} applies at every step. The product of all
operator norm bounds is \(\exp(O((\log r)^2))\), so all accumulated errors remain \(O(e^{-c\sqrt
r})\) after reducing \(c\).

For the product \(P\) of the \(L_N\)'s alone, \eqref{eq:h10} with \(D\) the preceding product gives
\[
 \langle P^*P\rangle\le(C'/\log r)^{c'\log r}+O(e^{-c\sqrt r}).
\]
By Cauchy--Schwarz applied to \(\langle O P\rangle\), this proves decay faster than any power.
The proof also works for \(S_x^+\) evolved under \(e^{itK}\), \(|t|\le r^{1/4}\), by first
restricting its evolution to the ball of radius \(\sqrt r/4\). Lieb--Robinson gives error
\(O(e^{-c\sqrt r})\), and the restricted Hamiltonian preserves total spin so the insertion has
the same charge. The same reasoning applies to evolution of \(S_y^-\) near \(y\), in either ordering.

The analytic function
\[
 z\mapsto Z^{-1}\operatorname{Tr}(S_x^+e^{zK}S_y^-e^{(1-z)K})
\]
is uniformly bounded on the strip \(0\le\Re z\le1\) by Schatten Hölder. On its vertical sides the
preceding estimate applies up to \(|\Im z|=r^{1/4}\) by cyclicity. Multiply by \(e^{z^2}\) to
suppress both tails and apply the maximum principle. This gives faster than polynomial decay
throughout the real interval. Global rotations give the same conclusion for all spin coordinates.
This proves the assertion without the sign assumption.
\end{proof}

\section{A zero-field four-point inequality}\label{sec:h5}

Under the sign hypothesis, conjugate sites with \(\eta_x=-1\) by a half-turn about axis 3. In
this basis define \(U^\pm\) to be ordinary raising and lowering matrices, corresponding to
\(\eta_x S_x^\pm\) in the original basis. For four such letters at arbitrary imaginary times on a
circle of circumference 1, with ties ordered, denote their ordered trace by \(A\), and analogous
two-letter traces with other insertions omitted by \(a_{ij}\). Normalize by \(Z\). More
precisely, take the trace of the cyclically ordered letters with the intervening factors
$e^{vK}$, where $v$ is the length of the corresponding time interval and the generator is
expressed in the rotated basis.

\begin{lem}\label{lem:stable}
The ordered moments are nonnegative and
\[
 |\sqrt A-\sqrt{a_{12}a_{34}}|
 \le\sqrt{a_{13}a_{24}}+\sqrt{a_{14}a_{23}} .
 \tag{12}\label{eq:h12}
\]
\end{lem}
\begin{proof}
First take spins \(1/2\). The trace polynomial obtained by inserting \(1+z_i U_i\) is stable in
right half-planes. Trotter-expand the exponential factors into two-site gates. Encode each tensor
entry by a monomial in its leg variables, with exponent 1 for an incoming up state or outgoing
down state, 0 otherwise. An identity wire contributes \(q_1+q_2\). Each pulse gives \(q_1+q_2+z\)
or \(q_1+q_2+zq_1q_2\), stable by reciprocation if needed. A positive bond exponential combines
identity and swap with nonnegative coefficients since \(\mathbf S_i\cdot\mathbf
S_j=P_{ij}/2-I/4\). A negative bond in the rotated basis uses
\(S_i^1S_j^1+S_i^2S_j^2-S_i^3S_j^3=\psi\psi^*/2-I/4\) for
\(\psi=|\uparrow\downarrow\rangle+|\downarrow\uparrow\rangle\). Its exponential likewise combines
identity and \(\psi\psi^*\). Each tensor gives a product of two pair sums of leg variables,
including the last tensor pairing the incoming legs and the outgoing legs.

Any nonzero nonnegative combination of those pair products is stable. The quadratic form has
positive direction \((1,1,1,1)\), and on the hyperplane of coordinate sum zero each product is a
negative square. Thus it has just one positive eigenvalue. If \(x>0\) coordinatewise and the
polynomial vanishes at \(x+iy\), then \(y\) is orthogonal to \(x\) for this form and has the same
strictly positive square, impossible. Contracting a wire means identifying its two leg variables
and extracting coefficient one in that variable by differentiation and specialization at zero,
since a matching pair has exactly one up-coded leg. Both operations preserve stability or give
zero by Gauss--Lucas and Hurwitz. Zero is excluded by the constant term of the final contraction.
Taking the Trotter limit preserves stability for the same reason.

For spin \(s\) use \(2s\) qubits with the total spin generators. Project once per site onto the
symmetric tensors, a projection commuting with all total spins, obtained as the limit of
\(\exp(t\sum_{i<j}(P_{ij}-I))\)
for \(t\to+\infty\) over pairs at that site. This is covered by the positive swap calculation.
Replace each pulse by the product over its qubits using the same variable, then truncate to
degree at most 1 in each \(z_i\) after contraction. This preserves stability because for degree
\(m\ge1\), reversing by \(z^m p(1/z)\), differentiating \(m-1\) times, reversing at degree 1,
then scaling \(z\mapsto mz\) gives \(m!(p_0+p_1 z)\). Thus the same claim holds in all spins. All
coefficients are nonnegative by the tensor expansion and odd moments vanish by charge.

Substitution \(z_i\mapsto-i z_i\) gives the real upper-half-plane stable polynomial \(1-\sum
a_{ij}z_i z_j+A z_1z_2z_3z_4\). Specialize \(z_3=s,z_4=t\) real. For a real stable bivariate
polynomial \(a+bz+cw+dzw\) one has \(bc-ad\ge0\) by solving for \(w\). Here this says
\[
 a_{12}+a_{13}a_{23}s^2+a_{14}a_{24}t^2
 +(a_{13}a_{24}+a_{14}a_{23}-A-a_{12}a_{34})st
 +A a_{34}s^2t^2\ge0 .
\]
Divide by \(st>0\) and minimize independently over \(st\) and \(s/t\), taking limiting infima
when a coefficient vanishes. Indeed the resulting inequality is
\[
 (\sqrt A-\sqrt{a_{12}a_{34}})^2
   \leq(\sqrt{a_{13}a_{24}}+\sqrt{a_{14}a_{23}})^2 .
\]
This gives \eqref{eq:h12}.
\end{proof}

\section{Contraction across a cut}\label{sec:h6}

\begin{proof}[Proof of Theorem~\ref{thm:thermal}, exponential decay]
We work in the original spin basis. Write \(G(x,y;u)\) for the absolute ordered expectation with
\(S_x^+,S_y^-\) at relative time \(u\). After the sign change of Section~\ref{sec:h5}, this is a nonnegative two-letter moment. For fixed \(r\) let \(F(r)\) be the supremum of \(G\) for separations at
least \(r\), all times and all allowed graphs and parameters for fixed \(S,b\). By
Section~\ref{sec:h4}, \(F(r)=O_M((1+r)^{-M})\) for every \(M\).

Take a box of radius \(L\) about \(x\), with \(R=\|x-y\|_\infty>2L+2\). Rotate its spins about
axis 3. The insertion at \(x\) has charge 1, and the one at \(y\) is fixed. Since conjugating
\(K\) rotates the inserted letters oppositely in the trace, differentiating by the Duhamel
formula writes the two-point function up to a unit phase as a sum over crossing edges \(zw\) of
integrals of four-letter functions with the additional insertion
\[
 \frac{i b_{zw}}{2}( S_z^+ S_w^- - S_z^- S_w^+ )
\]
up to sign. The integration intervals split at the two original letters and total length 1.

Both four-letter moments acquire the same sign \(\eta_x\eta_y\eta_z\eta_w\) under the conjugation
of Section~\ref{sec:h5}. In Lemma~\ref{lem:stable} use slots \(1,2=x,y\) and \(3,4=z,w\). The
product \(a_{12}a_{34}\) is identical for the two moments by rotation symmetry, so it cancels.
Each moment differs from this product by at most
\[
 C\sqrt{G(x,y;u)}\,D_L+C D_L^2,\qquad
 D_L=\sqrt{F(L)\,F(R-L-1)} .
\]
Indeed \(a_{34}\) is bounded by a spin constant. Equal-charge two-point functions are zero, and
every cross pairing joins \(x\) to distance at least \(L\) and \(y\) to distance at least
\(R-L-1\). With \(O(L)\) crossing edges, writing \(g=\sqrt G\) gives \(g^2\le C L(gD_L+D_L^2)\),
hence \(g\le C' L D_L\). Therefore
\[
 F(r)\le C''L^2 F(L) F(r-L-1)\qquad(r>2L+2).
\]
Fix \(L\) so large that \(C'' L^2 F(L)\le1/2\). Iteration proves exponential decay. By global
rotation symmetry the physical spin tensor is a scalar multiple of the identity and the
raising-lowering expectation is twice this scalar. This proves \eqref{eq:h1}.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\bibitem{CYL}
S.~Cao, X.~Yu and X.~Li, \emph{Critical continuity and periodic KMS uniqueness for three- and
higher-dimensional quantum Heisenberg antiferromagnets},
\href{https://hexagonmath.org/2612.09121v1}{Hexagon preprint 2612.09121v1}.
\bibitem{DHY}
J.~Ding, F.~Huang and P.~Yang, \emph{Exponential decay for the two-dimensional Heisenberg model},
\href{https://arxiv.org/abs/2611.04908}{arXiv:2611.04908}.
\bibitem{Hastings}
M.~B.~Hastings, \emph{Quantum belief propagation},
\href{https://arxiv.org/abs/0706.4094}{arXiv:0706.4094}.
\bibitem{MW}
N.~D.~Mermin and H.~Wagner, \emph{Absence of ferromagnetism or antiferromagnetism in one- or
two-dimensional isotropic Heisenberg models},
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{Phys. Rev. Lett. 17 (1966), 1133--1136}.
\bibitem{NS}
B.~Nachtergaele and R.~Sims, \emph{Lieb--Robinson bounds in quantum many-body physics},
\href{https://arxiv.org/abs/1004.2086}{arXiv:1004.2086}.
\bibitem{Classical}
OpenAI, \emph{Exponential decay in two-dimensional classical $O(n)$ models},
\href{https://github.com/openai/math/tree/main/preprints/Exponential-decay-in-two-dimensional-classical-On-models-September-23-2026}{research preprint, September 2026}.
\end{thebibliography}
\end{document}